\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools}
\usepackage[textwidth=143mm,textheight=222mm,centering,headheight=16pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{microtype,booktabs,array,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{RGB}{26,51,74}
\definecolor{sea}{RGB}{0,93,88}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdftitle={Undecidable intersection for strictly positive two-by-two integer matrices},
pdfauthor={},pdfcreator={LaTeX},pdfsubject={Decision problems for matrix semigroups},
bookmarksnumbered=true}
\renewcommand{\sectionmark}[1]{\markboth{\thesection\quad #1}{}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\TT}{\mathcal T}
\newcommand{\FF}{\mathcal F}
\newcommand{\eps}{\varepsilon}
\newcommand{\pr}{\parallel}
\newcommand{\mt}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}
\newcommand{\col}[2]{\binom{#1}{#2}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\scan}{\mathsf{scan}}
\newcommand{\guess}{\mathsf{guess}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\atlas}{\href{https://www.proofatlas.ai/open-problems/\#problem-two-by-two-nonnegative-matrix-code-freeness-decidability}{ProofAtlas entry 459}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Undecidable intersection for strictly positive two-by-two integer matrices\par}
\end{center}
\begin{abstract}
We prove that nonempty intersection of two finitely generated semigroups of strictly positive two-by-two integer matrices of positive determinant is computably enumerable complete. One generator on the left is the entire input. The right generators have a common determinant and generate freely even up to proportionality. The conclusion persists if we require words of equal length, allow equality up to scale, or impose both changes. We also prove completeness for the existence of a product with equal column sums and for intersection of translates of two fixed semigroups. In each construction the entries within every generator can be made arbitrarily close in relative size.

We use digit instructions of Quartz, Shevchenko, De Sterck and Liu and the triangular correction method of Peng. A uniform coefficient estimate gives a fixed alphabet for the correction. Specializing at a rational number small both at a prime and in the real absolute value allows exact checks on lines and strict positivity in one basis. Two stationary moves synchronize ordinary word lengths.
\end{abstract}

\section{Intersection and return to a line}\label{intro}
\sectionmark{Intersection}

Put
\[
 \TT=\{A\in\Z^{2\times2}: A_{ij}>0\text{ for all }i,j,\quad \det A>0\}.
\]
In this dimension these are exactly the strictly totally positive integer matrices. For a finite alphabet $G\subset\TT$, write $G^+$ for all products of one or more elements of $G$. Products are unconstrained, with repetitions allowed. The length of a word is the number of letters, so a condition on lengths refers to chosen factorizations. Write $U\pr V$ when one matrix is a nonzero scalar multiple of the other. In $\TT$ the scalar is necessarily positive and rational.

Call a set of inputs \emph{complete} if it is computably enumerable complete under computable many-one reductions. In particular, there is no algorithm deciding membership in it. The convention for intersection is that a yes instance has a common element. For the complementary emptiness question the corresponding class is co-computably enumerable.

We allow the integer entries of a single matrix to vary. In the first theorem that matrix is added to the generating set of one semigroup and can occur any number of times. It need never occur in a candidate word unless the matrices themselves force its use.

\begin{thm}\label{main}
There are finite $G,K\subset\TT$ with the following property. Write $G_E=G\cup\{E\}$ for the input $E\in\TT$. Each of the following sets of inputs is complete.
\begin{enumerate}
\item There are words over $G_E$ and $K$ with the same product.
\item There are such words with proportional products.
\item There are such words with the same product and equal lengths.
\item There are such words with proportional products and equal lengths.
\item Some product from $G_E^+$ has equal column sums.
\end{enumerate}
In all four comparisons both words must be nonempty. Distinct words over $K$ have nonproportional products. All generators in $K$ have the same determinant and the same pair of equal column sums. Replacing $G$ by its transpose gives completeness for the equal row sums condition.
\end{thm}

In particular the right side can be fixed and have unique factorizations. This differs from asking for the factorization of a specified target. For $G\subset\TT$ and any given target in $\TT$ a simple size bound suffices for that question. Each multiplication by a letter at least doubles the sum of all entries. Intersection asks for a target whose size is unknown on both sides.

The next statement places the varying datum entirely outside the products. We write $G^+A=\{UA:U\in G^+\}$, and use analogous notation for a left translate.

\begin{thm}\label{trans}
There are fixed finite $G,K\subset\TT$ and a fixed $A\in\TT$ such that for input $B\in\TT$ it is complete to decide whether
\[
                  UA=BV,\qquad U\in G^+,\quad V\in K^+ .
\]
Each of the other three versions, obtained by allowing proportionality, requiring the same number of letters for $U$ and $V$, or doing both, is complete as well. The conclusions about $K$ in Theorem~\ref{main} hold here too.
\end{thm}

For a positive matrix let $\lambda(A)$ be the quotient of its largest entry by its smallest entry. The following uniformity will be useful in separating the decision problem from the size of the projective images of the positive cone.

\begin{thm}\label{uniform}
Given any rational $\eta>0$, both theorems hold with $\lambda<1+\eta$ on every generator and translating matrix, including the admissible inputs. In Theorem~\ref{main} every generator determinant can moreover be taken to be a positive power of a single fixed integer greater than one.
\end{thm}

Here and below a restriction on inputs means that the reduction outputs elements of the stated domain, which itself has decidable membership for the restrictions in Theorem~\ref{uniform}. The constructions are effective for a given $\eta$. There is no requirement that a single pair of alphabets work simultaneously for every $\eta$.

\subsection{A distinction concerning freeness}

A code in a semigroup is a subset on which evaluation of nonempty words is injective. The question in \atlas, on decidability of code freeness for nonnegative two-by-two matrices, concerns all pairs of distinct words on a \emph{single} input alphabet. Theorems~\ref{main} and~\ref{trans} leave this question open. Indeed the two sides of our first theorem give two prescribed families of words. Testing freeness of their union allows additional comparisons within one family and between mixed words. In Section~\ref{length} we identify an unconditional relation among the left generators that persists even on every negative instance. Thus applying a freeness test to this union loses all the information about intersection.

\subsection{How to obtain both columns}

The key implication in Theorem~\ref{main} is especially simple to state. On the inputs of the reduction, if any left word has equal column sums, then there exist words on the two sides giving an exact equality with equal lengths. The first condition examines the action on just one line. To pass to equality of matrices we work over $\Z[X]$ and keep track of the action on a complementary vector. Each simulated instruction contributes a polynomial error. Its degree can exceed the number of letters used by the instruction. The excess is bounded independently of the counters, and the errors in consecutive instructions occur in shifted intervals. We use this observation twice, first to bound the alphabet and then to pay for the excess with a single fixed initialization.

After recovering an equality of matrices we must still preserve it on clearing denominators. We give a letter of determinant $X^w$ the weight $w$. Multiplying a specialized generator by $c^w$ then preserves every equality between words of the same weight. A separate step converts a weighted equality to an equality with equally many letters. This step allows the input letter to have unbounded weight.

\section{Relation to earlier work}\label{prior}
\sectionmark{Earlier work}

\subsection{Intersection and membership}

Markov established undecidability of matrix semigroup intersection in dimension four \cite{Markov}. Halava and Harju \cite{HH} credit Krom with the reduction to dimension three and give a proof for upper triangular integer matrices of order three. Bell obtains undecidability in that dimension even for nonsingular upper triangular matrices over the natural numbers \cite{Bell}. In dimension two Bell and Potapov \cite{BP} obtain a hardness result by intersecting a semigroup with the singleton consisting of the identity. For an account of these results and the distinction between intersection and orbit intersection see Dong \cite[Section 1]{Dong}. In particular, the ability to multiply on both sides by independently chosen words in Theorem~\ref{trans} is essential to the formulation.

There are strong decidability results for groups with restricted structure. Dong proves polynomial time decidability of intersection for Heisenberg groups over number fields and treats finitely generated two-step nilpotent groups \cite{Dong}. His work on nilpotent groups of bounded class \cite{DongNil} concerns identity and group problems. For the identity and group problems in complex Heisenberg groups see also Bell, Niskanen, Potapov and Semukhin \cite{BNPS}. These problems ask about an identity element or inverses within one semigroup. Every element in our integral semigroups expands the sum of the coordinates of each positive vector, precluding an identity element.

A second distinction concerns integrality. Potapov and Semukhin prove decidability of membership for nonsingular two-by-two integer matrices \cite{PS}, including matrices with negative entries. Their work also treats unimodular matrices with singular generators adjoined \cite{PSS}. For the complexity of identity in $\mathrm{SL}_2(\Z)$ and membership in subsemigroups of $\mathrm{GL}_2(\Z)$ see Bell, Hirvensalo and Potapov \cite{BHPI,BHPM}. Subgroup membership permits the use of inverses and has a connection with extended finite automata \cite{SS}. Diekert, Potapov and Semukhin study flat rational subsets in dimension two \cite{DPS}. Peng's construction for rational matrices \cite[Theorems 1.1 and 1.2]{Peng} gives complete identity and membership problems over $\mathrm{SL}_2(\Z[1/p])$ for each prime $p$. Clearing denominators in a word introduces a scalar depending on the word, which normally destroys a specified target. Two independent products permit the matching of these scalars.

\subsection{From mortality to line tests}

The mortality problem asks whether a product can be zero. Paterson's result in dimension three \cite{Pat} was followed by work on the low-dimensional problem \cite{BB,NR,BHP} and on quantitative bounds for mortality and vanishing of specified entries \cite{CHHN}. Quartz, Shevchenko, De Sterck and Liu \cite{Q} establish undecidability of mortality in dimension two. Their proof simulates a counter machine on lines, with a singular matrix to test for arrival at the target. Every generator in our theorems is invertible over $\Q$. A wrong terminal move can therefore survive indefinitely as a nonzero column. We arrange for it to stay in a set of lines disjoint from the target.

Vector and scalar reachability distinguish what one can infer from a single evaluated column or entry. See Gaubert and Katz \cite{GK} for formulations over semirings and Potapov and Semukhin \cite{PSV} for $\mathrm{SL}_2(\Z)$. Other nearby problems include affine reachability \cite{JK}, half-space reachability \cite{COSW}, and the existence of nonnegative products \cite{DOW}. Equal column sums is a vanishing test for a scalar with a signed input vector. It can hold among strictly positive matrices, and its truth is unchanged by individual positive rescalings of the generators.

\subsection{Codes and word restrictions}

General freeness questions and the dependence on alphabet size are treated by Cassaigne and Nicolas \cite{CN}. For two-by-two matrices, work on bounded languages by Charlier and Honkala \cite{CH} and on the special linear group by Ko and Potapov \cite{KP} illustrates the importance of the allowed words and determinants. The correspondence problems in \cite{ICP,BT} also illustrate how changing the permitted pairings of words changes a reduction. In our synchronized question the two words are required to have equal lengths. At a given position the letters are chosen independently. Even though the right words are uniquely decodable, the left word can depend on an arbitrarily long halting computation.

\subsection{Dependencies of the construction}

We use two specific ideas from recent proofs. The arithmetic in Sections~\ref{machine}--\ref{recover} follows the reversed program and the digit instructions of \cite[Sections 4--6 and Appendices C--D]{Q}. We give a formal series proof, including the wrong-guess branches needed to bound every possible residue. The use of sign copies and the passage from a column to a whole matrix by triangular correction follow \cite[Sections 2, 5 and 6.1]{Peng}. Here the correction will itself be a positive semigroup in suitable coordinates. We derive the coefficient estimate, the exact terminal test, synchronization and the common cone directly. The proofs below require no decision-theoretic result about matrix semigroups as an assumption.

\section{A fixed program on positive periods}\label{machine}
\sectionmark{The reversed program}

We first describe a finite graph with partial arithmetic instructions on a positive integer $m$, the \emph{period}. Our convention is $\N=\{0,1,2,\ldots\}$. The designated start has no incoming edges. The goal concerns reachability of a particular value at a particular vertex, with no restriction on the lengths of paths or on values along them.

\begin{lem}\label{counter}
There is a fixed two-counter program with a halting state such that the set $\mathcal H$ of $\rho\in\N$ for which the program halts from $(\rho,0)$ is complete. Its instructions are increment with a specified successor and branch on zero with a decrement on the positive branch.
\end{lem}

\begin{proof}
We recall the encoding to specify precisely what is required of the input. For the classical counter machine formalism see Minsky \cite{Minsky}, and for small universal register machines see Korec \cite{Korec}. Take one fixed universal Turing machine with complete halting set. It can use two stacks, storing the symbols on the two sides of the head and retaining the scanned symbol in the finite control. A move pushes the symbol written on one stack and pops the other, taking an empty pop as blank. Trailing stored blanks cause no difficulty.

Give the symbols positive digit values strictly less than a fixed radix $r$. A stack is an integer with top symbol in the units position and empty stack zero. A fixed finite list of registers and the instructions in the lemma suffice. Pushing multiplies by $r$ and adds a fixed digit. Popping takes the quotient and keeps the remainder in the finite control. Multiplication is implemented by transferring one unit at a time to a scratch register with $r$ increments per transfer, then transferring back. Division transfers one unit per complete group of $r$ and tracks the incomplete group in the control. An unconditional jump can be implemented by increment and immediate conditional decrement. The initial register values encoding the tape and any fixed initial control convention are computable from the input.

For a finite number of registers $z_i$, store $\prod_i p_i^{z_i}$ in one counter using distinct fixed primes $p_i$, with the second counter initially zero. A register increment multiplies by $p_i$. For the decrement branch divide into the scratch counter and keep the remainder. If it is zero, transfer the quotient back. Otherwise reconstruct the original integer by multiplication and addition of the remainder and take the zero branch. The scratch counter is empty after each operation. Initial control information can be included in the encoded registers by a finite choice of flags. Equivalently one can begin with the input stack to the right of a fixed scanned blank.

The resulting initial product of prime powers is a computable function of the tape input. Thus the inputs of the form $(\rho,0)$ already include a many-one reduction from the universal halting set. On all other inputs the same program still gives an enumerable halting condition. We may take a single halting state, without outgoing instructions and distinct from the initial state.
\end{proof}

\begin{prop}\label{program}
There is a fixed finite graph with distinguished distinct vertices $s$ and $f$ and the following instructions on $m\ge1$.
\begin{enumerate}
\item Increment $m\mapsto m+1$.
\item Test a specified set of residues modulo a fixed positive integer, leaving $m$ unchanged.
\item Divide $m$ by $\ell$ when $\ell\mid m$, for $\ell=2,3$.
\item Replace $m$ by $\ell m/5$ when $5\mid m$, for $\ell=2,3$.
\end{enumerate}
An instruction outside its domain has no output. There is a path from $(s,1)$ to $(f,2^\rho)$ if and only if $\rho\in\mathcal H$. The vertex $s$ has no incoming edges and its only exit is a test always satisfied.
\end{prop}

\begin{proof}
First run the counter program forwards, interpreting the counters as $v_2(m)$ and $v_3(m)$, the exponents of 2 and 3 in $m$. At the initial state $f$ use $m=2^\rho$. An increment multiplies by the corresponding prime $\ell$. A zero branch tests $\ell\nmid m$, and the positive branch, defined for $\ell\mid m$, replaces $m$ by $5m/\ell$. The exponents change exactly as required, since 5 affects neither counter. The factor 5 makes the inverse move a contraction of the type in part 4.

At the halting state allow a loop $m\mapsto m-1$ whenever $m>1$. Every halt can be followed by reduction to period 1. Reaching that state at period 1 conversely entails entry into the halting state. Reverse every edge as a relation, including the new loop. The inverse of the positive branch is defined on every multiple of 5 since $\ell m/5$ is then a multiple of $\ell$. The reversed loop is an increment, and the inverse of a zero branch is the same test. Finally add a fresh start $s$ with one unconditional test leading into the old halting state. Reversal preserves the endpoints of every finite path in the required order, proving the assertion.
\end{proof}

This argument permits revisiting $f$ before the end. Testing the period exactly at $f$ will be important. Accepting only the correct vertex and a correct initial digit there would admit many unintended periods.

\section{Digit operations over the polynomial ring}\label{digit}
\sectionmark{Digit operations}

Let $X$ be an indeterminate. For $n\ge0$ put
\begin{equation}\label{basis}
 W=\col{1}{-X},\qquad Y_n=\col{X^n}{1-X^{n+1}},\qquad
 C_n=[W,Y_n],\qquad \det C_n=1 .
\end{equation}
The integer $m$ is represented by $Y_{m-1}$. In this section and the next two sections all states have local coordinates. A separate change of coordinates will later encode the states themselves.

\subsection{Deleting a digit}

A local column $v=(a,c)^t$ has $a,c\in\Z[X]$ and $c(0)=1$. Associate to it
\[
              \tau(v)=X a/c\in X\Z[[X]] .
\]
We use $[X^i]$ for coefficient extraction. The digit read at $v$ is $[X]\tau=a(0)$. In particular
\[
                    \tau(Y_{m-1})=\frac{X^m}{1-X^m}.
\]
Let $\Delta=\{-1,0,1,2,3,4\}$. Put
\begin{equation}\label{local}
 M_{\delta,k}=\mt{\delta}{0}{Xk}{1},\qquad
 D_e=\mt{1}{-e}{0}{X},\qquad
 T=M_{\delta,k}D_eM_{1,h}
\end{equation}
for $\delta=\pm1$, $e\in\Delta$, $h,k\in\Z[X]$. A directed edge with this label can be used when $a(0)=e$. It acts by $v\mapsto Tv/X$. In formulas, setting $c_1=c+Xha$ and $u=a-ec_1$, the result is
\[
                     \col{\delta u/X}{c_1+ku}.
\]
Thus the new column is polynomial with second entry 1 at zero. The matrix before division by $X$ has determinant $\delta X$.

\begin{lem}\label{primitive}
A legal path starting from $Y_n$ produces columns whose entries generate the unit ideal in $\Z[X]$. In particular a final series $X^m/(1-X^m)$ forces the exact column $Y_{m-1}$.
\end{lem}

\begin{proof}
The claim about the initial ideal follows from \eqref{basis}. Applying the adjugate of $T$ to $Tv/X$ gives $\delta v$, so the new ideal contains the old one. If the series is as indicated, the first coordinate in the basis $C_{m-1}$ is zero. Hence the column is a polynomial multiple of $Y_{m-1}$. The ideal condition forces that multiple to be a unit, necessarily $1$ or $-1$, and the value of the second entry at zero gives $1$.
\end{proof}

On series, $M_{\delta,k}$ acts by $\tau\mapsto\delta\tau/(1+k\tau)$. The middle deletion with its scalar normalization acts by $\tau\mapsto\tau/X-e$. Write
\[
 U(\tau)=\frac{\tau}{1-\tau},\qquad
 V(\tau)=\frac{\tau}{1+\tau},\qquad N(\tau)=-\tau .
\]
Both $U$ and $V$ preserve the leading exponent and coefficient of a nonzero series. Products of the corresponding matrices $M$ still have the indicated form since the product of two of them is $M_{\delta_1\delta_2,k_1\delta_2+k_2}$. We always include any of these operations following a deletion in its \emph{same} edge. An operation just before deletion will only be needed with sign $+1$.

\subsection{Scans, guesses and finite control}

For $e\ne0$, let $\scan(e)$ denote the sequence of deletions $0^*e$. If the input is nonzero of order $j$ in $X$, successful completion means exactly that its leading coefficient is $e$. It takes $j$ edges and the output is
\begin{equation}\label{scan}
                              X^{-j}\tau-e .
\end{equation}
Here the zeros remove $j-1$ positions, and the final edge removes one more. If the series is zero the scan can loop forever and cannot finish. The operation $\guess$ consists of $0^+$, with nondeterministic choice of how many zeros to delete. For input of order $j$ the possible numbers $b$ of deletions range from $1$ to $j-1$, and the output before any following operation is $X^{-b}\tau$.

These descriptions give genuine finite graphs with no silent transitions. For a scan include a direct final edge and a path beginning with a zero into a private state where zeros can repeat until the final edge. For a guess include a final zero edge and an optional nonempty string of preceding zeros in private states. The distinction between final and preceding zero edges permits a prescribed postcomposition only on the last one. If an operation precedes the first deletion, split off that deletion on both the direct and the longer path. Tests can store a residue by duplicating the relevant states. Give each instruction its own interior states and identify only the stated program boundaries. This prevents changing instructions in the middle of a scan. The only arbitrarily repeated matrix within each such stage is $D_0$.

\begin{lem}\label{basic}
A test on $m$ can be implemented by $\scan(1)$ with a residue count. Increment can be implemented by $\scan(1)$ preceded by $M_{1,1-X}$. In either instruction every prefix has digit in $\{0,1\}$.
\end{lem}

\begin{proof}
For a test the first term of $X^m/(1-X^m)$ is $X^m$. Counting the final deletion gives exactly $m$ positions. Permit that deletion only for accepted residues. By \eqref{scan} it restores the original series. For increment the preliminary map gives
\[
 \frac{X^m}{1-X^m+(1-X)X^m}=\frac{X^m}{1-X^{m+1}}.
\]
The first term is unchanged. Removal by \eqref{scan} gives $X^{m+1}/(1-X^{m+1})$. All digits along the scans are zeros until the single 1, including on a rejected test. Exactness of the output columns follows from Lemma~\ref{primitive}.
\end{proof}

\section{Arithmetic by comparison of exponents}\label{compare}
\sectionmark{Comparison}

The remaining instructions need a comparison whose two possible outcomes for the parameter 5 must be separated. We include the details because unsound choices that lead into a partly executed instruction are also possible matrix words.

\subsection{Counting the initial ones}

Choose $k=2,3$ for division by $k$, and $k=5$ for either contraction. Beginning with period $m$, perform $\guess$ and then $U$. If $b$ zeros were deleted, write $a=m-b\ge1$. The resulting series is
\begin{equation}\label{comparison}
             F=\frac{X^a}{1-X^a-X^{a+b}} .
\end{equation}
Use $k$ successive $\scan(1)$ operations, applying $V$ on the last edge of the last one. Next perform $\scan(2)$ followed by $N$ and then $U$. This whole sequence will be called the comparison. As before, postcompositions are part of the preceding final edges.

\begin{lem}\label{ones}
The comparison completes precisely in the following cases.
\begin{enumerate}
\item $b=(k-1)a$.
\item $k=5$ and $a<b<2a$.
\end{enumerate}
Throughout the sequence up to the last deletion, all digits at legal prefixes lie in $\{0,1,2\}$.
\end{lem}

\begin{proof}
Expanding the geometric series, the contributions with $j$ uses of $X^{a+b}$ and $u-j$ uses of $X^a$ have coefficient $\binom uj$ at exponent $(u+1)a+jb$, for $u\ge j$. In particular $j=0$ gives 1 at all positive multiples of $a$. For $j=1$ the first two contributions are 1 at $2a+b$ and 2 at $3a+b$. All $j\ge2$ begin strictly later than $3a+b$.

If $b=ha$, the first overlap is at $(h+2)a$ and gives coefficient 2, preceded by $h+1$ ones at nonzero positions. Otherwise write $ha<b<(h+1)a$ with $h\ge0$. At $3a+b$ there is a 2 with no overlap. The preceding nonzero coefficients are $h+3$ ones at multiples of $a$ and one extra 1 at $2a+b$. In both cases the position of the first 2 determines completion since each successful scan simply removes the first nonzero term and shifts, and $V$ preserves the next leading term. Requiring exactly $k$ ones gives the two stated alternatives. A rejected scan can reach only a zero or the first nonmatching leading digit.
\end{proof}

\subsection{The divisible case}

Assume $m=ka$ and write $y=X^a$ and $H=1+y+\cdots+y^{k-1}$. The first $k$ nonzero terms are $y,\ldots,y^k$, each with coefficient 1. Immediately after their deletion, before $V$, the series is
\[
 y^{-k}\left(\frac{y}{1-y-y^k}-yH\right)
            =\frac{y(H+1)}{1-y-y^k}.
\]
The identity follows by multiplying through and using $(1-y)H=1-y^k$. Applying $V$ gives $y(H+1)/H$. The next scan deletes its leading $2y$, leaving $(1-H)/H$. Negation and $U$ therefore give
\begin{equation}\label{list}
                         H-1=y+\cdots+y^{k-1}.
\end{equation}
For $k=2$ apply one further $U$ on the same final edge, obtaining $y/(1-y)$. For $k=3$ use one further $\scan(1)$ followed by $U$ to obtain the same answer. These are exactly divisions of the period, by Lemmas~\ref{primitive} and~\ref{ones}.

For $k=5$ and desired output period $\ell a$, $\ell=2,3$, remove $4-\ell$ terms by $\scan(1)$ and apply $V$ at the end. The output to this point is
\begin{equation}\label{truncated}
             \frac{S_\ell-1}{S_\ell},\qquad
             S_\ell=1+y+\cdots+y^\ell .
\end{equation}
At least one removal is required for either value of $\ell$. This fact eliminates the second alternative of Lemma~\ref{ones}.

\subsection{The extra branch for five}

\begin{lem}\label{wrong}
Suppose $k=5$ and $b=a+d'$ with $0<d'<a$. The first removal scan cannot complete. Its possible digits belong to $\{0,-1,3,4\}$.
\end{lem}

\begin{proof}
The first five ones in \eqref{comparison} are at
\[
                     a,\ 2a,\ 3a,\ 3a+d',\ 4a .
\]
Immediately after deleting them, before $V$, the remainder is
\[
             T=2X^{d'}+X^a+O(X^{a+d'}).
\]
Here $O(X^r)$ means membership in $X^r\Z[[X]]$. Indeed the term with one use of $X^{a+b}$ at $4a+d'$ has coefficient 2, the ordinary multiple $5a$ contributes 1, and all other remaining contributions begin at $5a+d'$ or later. The next scan after $V$ deletes $2X^{d'}$. Write $\xi$ for the result after negation. Then
\[
 \begin{aligned}
       \xi&=2-X^{-d'}T/(1+T),\\
       (1+T)\xi&=4X^{d'}-X^{a-d'}+O(X^a).
 \end{aligned}
\]
The leading coefficient is 4 if $2d'<a$, is 3 if $2d'=a$, and is $-1$ if $2d'>a$. Multiplication by $1+T$ and the subsequent map $U$ do not change this leading coefficient. The first removal expects 1 and fails after any intervening zeros.
\end{proof}

For example, at $m=10$ the choice $a=2$, $b=8$ gives \eqref{list} with $y=X^2$ and four terms. The choice $a=4$, $b=6$ also passes the comparison. Here $2d'=a$, so the leading coefficient following the comparison is 3. Ignoring this additional branch in a proof of the digit bound would omit a reachable residue.

\section{Recovery of the contracted period}\label{recover}
\sectionmark{Recovery}

The series \eqref{truncated} retains several copies of the basic exponent. We must turn it into the unary series of period $\ell a$ while allowing only finitely many types of local edges. A second group of guesses suffices.

\begin{lem}\label{contract}
Starting from \eqref{truncated}, perform the following stages in order.
\begin{enumerate}
\item Apply $\scan(1)$.
\item Repeat $\guess$ followed by $V$ exactly $\ell-1$ times.
\item Apply $\scan(-1)$ followed by $U$ twice on its final edge.
\item Perform $\ell$ successive $\scan(1)$ operations.
\end{enumerate}
At least one path completes. Every completed path returns $X^{\ell a}/(1-X^{\ell a})$, and all digits at prefixes are in $\{-1,0,1,2\}$.
\end{lem}

\begin{proof}
In stage 1 the scan consumes $a$ digits and yields
\[
                 \frac{1+y+\cdots+y^{\ell-1}}{S_\ell}-1
                            =-\frac{X^{\ell a}}{S_\ell}.
\]
Let $r_0=\ell a$. If the $i$th guess deletes $b_i$ zeros, put $r_i=r_{i-1}-b_i$. The exact restrictions and the series after $i$ guesses are
\begin{equation}\label{guesses}
 r_0>r_1>\cdots>r_i\ge1,\qquad
               -\frac{X^{r_i}}{S_\ell-\sum_{h=1}^i X^{r_h}} .
\end{equation}
Indeed the denominator has constant term 1, so the leading coefficient before the next guess is $-1$, and each application of $V$ subtracts the current monomial from the denominator. A failed attempt to go further encounters $-1$. Conversely every such decreasing sequence can be chosen.

Set
\[
 H_*=\sum_{j=1}^{\ell}X^{ja}
                 -\sum_{h=1}^{\ell-1}X^{r_h}.
\]
The next scan leaves $1-1/(1+H_*)$. Two applications of $U$ give
\begin{equation}\label{recovercheck}
                               \frac{H_*}{1-H_*}.
\end{equation}
If the $r_h$ are all multiples of $a$, they must be exactly $(\ell-1)a,\ldots,a$. This choice is allowed, and $H_*=X^{\ell a}$. All final scans then succeed and preserve the required series.

Otherwise let $D$ be the smallest $r_h$ that is not a multiple of $a$. In $H_*$ its coefficient is $-1$ and all lower nonzero terms have positive coefficient 1 at multiples of $a$. In the expansion $\sum_{i\ge1}H_*^i$ the coefficient at $D$ is still $-1$. A product of at least two lower terms cannot reach this exponent. Below it, only the exponents $a$ and possibly $2a$ are available since $D<\ell a\le3a$. Their coefficients are at most 1 and 2 respectively. There are at most $\ell-1$ nonzero positions before $D$. Thus either a 2 blocks one of the final scans or the $-1$ does. None of the higher coefficients can be read. This proves both the output claim and the prefix bound.
\end{proof}

\subsection{The complete local graph}

Table~\ref{table} records how the postcompositions are attached. In the table operations are written in chronological order. Parentheses with exponents signify repetition, and a slash specifies operations on the final edge, in the order displayed. Let $L_k$ be the comparison of Section~\ref{compare}, written in the same notation as
\[
 \guess/U,\quad \scan(1)^{k-1},\quad
 \scan(1)/V,\quad \scan(2)/N,U .
\]
All interiors are private even when a stage is identical in two instructions.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}p{.28\linewidth}p{.65\linewidth}@{}}
\toprule
Instruction & Stages\\
\midrule
Residue test & $\scan(1)$ with the final edge guarded by the count\\[3pt]
Increment & $\scan(1)$ with $M_{1,1-X}$ before its first deletion\\[3pt]
Division by 2 & $L_2$ with an extra $U$ on the last edge\\[3pt]
Division by 3 & $L_3$, then $\scan(1)/U$\\[3pt]
Contraction by $\ell/5$ & $L_5$, then $4-\ell$ scans of 1 with $V$ on the final edge of the last scan, then the four stages of Lemma~\ref{contract}\\
\bottomrule
\end{tabular}
\caption{Local realization of the partial instructions.}\label{table}
\end{table}

\begin{prop}\label{graph}
There is a fixed expanded graph of edges \eqref{local} starting from $Y_0$ at $s$ with the following properties.
\begin{enumerate}
\item All columns at program vertices are $Y_j$ for $j\ge0$. Reachability of $Y_{2^\rho-1}$ at $f$ is equivalent to $\rho\in\mathcal H$.
\item Every legally reached local column, including every unfinished instruction, has second coordinate 1 at zero and first coordinate in $\Delta$ at zero.
\item The number of local factors different from $D_0$ in any one completed instruction has a fixed bound.
\end{enumerate}
\end{prop}

\begin{proof}
Use Table~\ref{table} on each edge of Proposition~\ref{program}. The proofs above give every output on the indicated domains, exclude every output outside them and establish the digit bounds before and during rejection. In particular the extra branch of Lemma~\ref{wrong} never reaches the recovery stage. Lemma~\ref{primitive} identifies the columns exactly. Concatenate the instructions at program vertices. Each stage requires special matrices only at its first or last deletion, with the other edges given by $D_0$ even when a residue is being counted. There are finitely many stages in each instruction type. This proves the third assertion.
\end{proof}

\section{Forcing the order of the letters}\label{order}
\sectionmark{Order of letters}

So far both the current vertex and a digit test governed which edge could be used. We now prove a statement about all words in a set of matrices. The arithmetic simulation on legal paths continues to take place over $\Z[X]$. To exclude all the other words we will specialize at a rational number.

\subsection{Sign copies and disjoint residues}

Duplicate each vertex of the expanded graph with signs $\eps=\pm1$. A local edge of determinant $\delta X$ leads from a vertex of sign $\eps$ to the target of sign $\eps\delta$. Write $y,z$ for signed vertices. For distinct positive multiples $b_y$ of 12 define
\begin{equation}\label{state}
 H_y=\mt{\eps_y}{b_y}{0}{1},\qquad
               F_{zy}=H_z T H_y^{-1}
\end{equation}
for an edge from $y$ to $z$, with the local label understood. Choose once and for all a prime $p>\max_y b_y+12$. The sets
\[
                         b_y+\eps_y\Delta
\]
are pairwise disjoint modulo $p$ and miss zero. Indeed they are contained in the integer intervals $[b_y-4,b_y+4]$ inside $(0,p)$. Also, within a set different digits give different residues.

Every matrix $F_{zy}$ has determinant $X$. At $X=0$ it has second row zero and first row
\begin{equation}\label{top}
                         (1,-b_y-\eps_y e).
\end{equation}
This follows by multiplying \eqref{state}, since $\eps_z\delta\eps_y=1$. The first row depends on the source and digit alone. Two possible choices with the same source and digit are permitted whenever the corresponding graph edges exist.

For the rest of the paper $f$ in $H_f$ refers to the positive copy of the final program vertex. We may begin in either sign copy of $s$, so every unsigned path to the final vertex has a signed lift ending at this copy.

\subsection{A permanent failure condition}

Take any prime $q>p$, and put $x=p/q$. For evaluation at $x$ we use reduction modulo $p$ in the ring
\[
              \Z_{(p)}=\{a/b\in\Q:p\nmid b\},
\]
where the displayed representation need only exist. An element is a unit if it has nonzero residue. Any polynomial with integer coefficients evaluates in this ring and reduces to its constant term modulo $p$. We have $v_p(x)=1$. A line here is a one-dimensional rational subspace. Scalar normalization of a vector spanning a line is allowed.

Let $S=(0,1)^t$. The initial line is $\Q S$. At a signed vertex $y$ with legal column $v$ the encoded line is that of $H_y(x)v(x)$, where constant matrices may also be written without the argument. It has a representative with second coordinate a unit and ratio of first to second coordinate in $b_y+\eps_y\Delta$ modulo $p$. Call a line \emph{failed} if it has an integral representative over $\Z_{(p)}$ with first coordinate a unit and second coordinate zero modulo $p$. These two types are disjoint. Indeed on a failed line the second coordinate divided by the first is in $p\Z_{(p)}$, whereas the reverse quotient is integral on every encoded line and on $\Q S$.

\begin{lem}\label{failure}
A polynomial matrix with top left entry 1 at zero and bottom row zero at zero preserves the set of failed lines after evaluation at $x$, provided it is nonsingular there. If its top row is $(1,-r)$ at zero, applying it to an integral column with second entry a unit and ratio different from $r$ modulo $p$ produces a failed line.
\end{lem}

\begin{proof}
Modulo $p$ the image of $(a,c)^t$ is $(a-rc,0)^t$. In each assertion the first entry is a unit, which proves both claims.
\end{proof}

In particular an arithmetic letter used on the initial line always fails. On an encoded line the only arithmetic letters avoiding failure are those with the right source and the exact formal digit. For those letters the action before division produces precisely $x$ times the next encoded column by \eqref{local}. Thus specialization creates no new valid path. The argument applies even at a vertex with no outgoing letter for its actual digit.

\subsection{Initialization and initial padding}

For a signed program vertex and an index $j$ put
\[
           L_{y,j}=H_y C_j\diag(\eps_y,1),\qquad \det L_{y,j}=1 .
\]
At a start copy write $L_y=L_{y,0}$. We shall use the following letters with different choices of $u\ge1$.
\begin{equation}\label{init}
             I_{y,u}=L_y\diag(1,X^u),\qquad y\text{ over }s .
\end{equation}
They send $S$ to $X^u H_y Y_0$. Their first row at zero is $(1,0)$ and their second row vanishes there. The same rows occur for a padding letter $D_0$. All these letters can be used on the initial line. At an encoded line all of them fail, by Lemma~\ref{failure}.

Let $\FF$ consist of all arithmetic letters, the two $I_{y,1}$ and $D_0$. In this alphabet each determinant is $X$.

\begin{prop}\label{path}
For $n\ge0$ there is a word over $\FF(x)$ taking $\Q S$ to the line of $H_fY_n(x)$ if and only if the unsigned graph reaches $Y_n$ at $f$. Every such word, read in order of action, consists of some initial padding, an initialization and a legal signed path. For its polynomial product $U$ of length $m$ one has
\begin{equation}\label{secondcol}
                           US=X^m H_fY_n .
\end{equation}
\end{prop}

\begin{proof}
Only padding is possible before initialization in a word avoiding failure. Padding alone leaves $\Q S$ unchanged, a line whose ratio is zero modulo $p$. Initialization takes the product to a start copy and all later choices must be legal arithmetic edges. The target residue forces the correct final copy. By Proposition~\ref{graph} the local column at this program vertex is $Y_j$ for some $j\ge0$. Since $0<x<1$, the numbers
\[
                          \frac{x^j}{1-x^{j+1}}
\]
decrease strictly with $j$. Thus $j=n$. Applying the polynomial identities for the individual edges proves \eqref{secondcol} without any possible unit or sign ambiguity. Conversely any successful unsigned path can be lifted by an appropriate initial sign, and any number of padding letters may act first.
\end{proof}

Throughout this argument the alphabet may be regarded as a set of matrices. If several labels have the same matrix value, we can choose any label representing a given letter. The first-row test and the legal transition identity hold for that label. In particular no uniqueness assumption for paths on the left is needed.

\section{A fixed correction alphabet}\label{corr}
\sectionmark{Correction digits}

We now lift \eqref{secondcol} to a matrix equality. The second column is known, and the remaining freedom is addition of a multiple of it in appropriate coordinates. The key estimate controls that multiple coefficient by coefficient, before $X$ is specialized.

\subsection{One complete instruction}

Suppose the initial and final signed boundary data of an instruction are $(y,j)$ and $(z,i)$ in the indexing of the frames $L_{y,j}$. Let $l\ge1$ be the number of edges. Let $V$ be the product of their local matrices $T$ in order of multiplication, so that the product of the actual arithmetic letters is $H_z V H_y^{-1}$. Then
\begin{equation}\label{framed}
 L_{z,i}^{-1} H_z V H_y^{-1} L_{y,j}
                    =\mt{1}{0}{\beta}{X^l}.
\end{equation}
Indeed the second column follows from the exact local action and the determinant of the framed product is $X^l$. The upper left entry therefore equals one by cancellation in $\Z[X]$. From \eqref{basis} one has
\[
 C_i^{-1}=\mt{1-X^{i+1}}{-X^i}{X}{1},
 \qquad
                   \beta=\eps_y (X,1)V W .
\]
In particular the possibly very large indices $i,j$ do not enter this last expression through the endpoint frames.

\begin{lem}\label{coeff}
There are effectively computable fixed integers $d,J\ge1$ such that every instruction satisfies
\begin{equation}\label{bounds}
 \beta\in X\Z[X],\qquad
 \deg\beta\le l+d,\qquad
               |[X^r]\beta|\le J\quad(r\ge0).
\end{equation}
\end{lem}

\begin{proof}
The bottom row of the leftmost local matrix vanishes at zero. Since $l\ge1$, the displayed formula for $\beta$ gives divisibility by $X$. Let $h_*$ bound the number of factors different from $D_0$ by Proposition~\ref{graph}. Let $D\ge1$ bound the degrees of entries of all local matrices. The contribution to the degree from the factors $D_0$ is at most $l$, that from the other factors at most $h_*D$, and that from $W$ and $(X,1)$ at most two. Thus $d=h_*D+2$ suffices.

For a polynomial $P$ set $\|P\|_1=\sum_r|[X^r]P|$ and for a column use the maximum of the two such norms. Convolution gives $\|PQ\|_1\le\|P\|_1\|Q\|_1$. Let $B_*$ be at least 1 and bound the largest row sum of the entry norms of every local matrix. Multiplication of a column by $D_0$ does not change its norm. Each exceptional factor increases it by at most a factor $B_*$. Starting with $\|W\|=1$ and applying $(X,1)$ at the end gives $\|\beta\|_1\le2B_*^{h_*}$. Taking this last bound for $J$ proves the assertion.
\end{proof}

\subsection{The overlap estimate}

Write
\[
 B(\beta,l)=\mt{1}{0}{\beta}{X^l},\qquad
                    K_j=B(jX,1).
\]
The basic multiplication rule is
\begin{equation}\label{block}
 B(\beta,l)B(\beta',l')=B(\beta+X^l\beta',l+l').
\end{equation}
Allow a list of complete instruction blocks \eqref{framed} followed on the right by any blocks $B(0,u)$, $u\ge1$, of total weight at least $d$. Denote the total of all the second arguments by $m$.

\begin{lem}\label{overlap}
Every such product is $B(\gamma,m)$ with
\[
       \gamma=\sum_{r=1}^m j_r X^r,\qquad
                 |j_r|\le M,\qquad M=(1+d)J .
\]
It equals $K_{j_1}\cdots K_{j_m}$, in the displayed order.
\end{lem}

\begin{proof}
By \eqref{block} an instruction of weight $l$ having total weight $t$ to its left contributes $X^t\beta$. By Lemma~\ref{coeff} the possible exponents split into
\[
                 [t+1,t+l]\quad\text{and}\quad[t+l+1,t+l+d].
\]
The first intervals for different instructions are disjoint. The second intervals have distinct integer left endpoints since all weights are positive. A fixed integer belongs to at most $d$ of these latter intervals. Thus each coefficient is bounded by $J+dJ$ in absolute value. The final zero blocks on the right ensure that even the largest endpoint is at most $m$. Multiplying the indicated $K$ matrices by \eqref{block} proves the factorization.
\end{proof}

The block on the right is important. Left multiplication by $B(0,u)$ raises both the largest possible exponent and the available degree by $u$. Right multiplication raises only the available degree. For example, an error $X^{l+1}$ in a single instruction of weight $l$ needs one extra position at the right, however many zero digits have already been placed at the left.

\begin{cor}\label{success}
If a path in Proposition~\ref{path} is preceded in order of action by at least $d$ initial padding letters, its product of length $m$ has the form
\begin{equation}\label{pathcorr}
                  U=H_f C_n K_{j_1}\cdots K_{j_m},
                   \qquad |j_r|\le M .
\end{equation}
\end{cor}

\begin{proof}
Use \eqref{framed} at every program boundary. Interior frames cancel, the terminal frame is $H_f C_n$, and the initialization in its output frame contributes $B(0,1)$. The initial padding letters supply the remaining zero blocks. Apply Lemma~\ref{overlap}.
\end{proof}

\subsection{Unique decoding at a rational base}

From now on require also $q>2M$. Set $\mathcal D=\{K_j: |j|\le M,\ j\in\Z\}$.

\begin{lem}\label{free}
Distinct words in $\mathcal D(x)$ have nonproportional products. The same holds for the alphabet of all ordered two-letter blocks $\mathcal D(x)^2$.
\end{lem}

\begin{proof}
A product before specialization has top row $(1,0)$, lower right entry $X^m$ with $m$ the length, and lower left entry $\sum_{i=1}^m j_iX^i$. Thus proportionality after specialization forces equality and then equality of lengths since $0<x<1$. A nonzero difference polynomial of the lower left entries would have leading coefficient $a$ with $0<|a|\le2M$. Writing $h$ for its degree, multiplying its value at $p/q$ by $q^h$ and reducing modulo $q$ gives $a p^h\equiv0\bmod q$, which is impossible. Hence the strings agree. For two-letter blocks flatten the string and use the unique subdivision into consecutive pairs starting at its first position.
\end{proof}

This argument uses the denominator to ensure uniqueness. A bound on the digits relative to the numerator $p$ is unnecessary. We can therefore choose $p$ solely for the state separation and then make $x$ as small as the real estimates require.

\section{An exact test with one varying letter}\label{terminal}
\sectionmark{The terminal test}

For the problem without translations we replace the final frame by a generator that can occur anywhere in a word. Our objective is that a first return to $\Q S$ both forces the target period and cancels the frame. We give all letters an integer weight $w$ so that their determinant is $X^w$.

\subsection{The fixed part of the left alphabet}

Keep the arithmetic letters \eqref{state} with weight one. Omit the separate padding letter. Use $I_{y,d+1}$ of weight $d+1$ at each of the two start copies. Include also two stationary letters at each such copy,
\begin{equation}\label{stationary}
             J_{y,w}=L_y B(0,w)L_y^{-1},\qquad w=1,3 .
\end{equation}
Let $\mathcal L$ be this fixed alphabet. The weights in \eqref{stationary} are indicated by $w$ itself. The two letters will serve to adjust the word length in Section~\ref{length}.

At $X=0$ the matrix $L_y$ equals
\[
                         \mt{1}{b_y+\eps_y}{0}{1}.
\]
Thus $J_{y,w}$ has top row $(1,-b_y-\eps_y)$ and zero bottom row at zero. A legal visit to this start copy is on the line of $H_yY_0$, whose digit in local coordinates is 1. On its exact column the stationary letter acts by $X^w$. All attempts to use it on $\Q S$ or at a different vertex fail. By construction there is no incoming arithmetic edge to a start copy. Consequently, until a first terminal move, these letters can occur in a word avoiding failure only immediately after initialization and before the first arithmetic edge, in order of action.

\subsection{A variable test of arbitrary depth}

For an index $n\ge0$ use one further letter of weight $n+1$ given by
\begin{equation}\label{terminaleq}
 E_n=B(0,n+1)(H_f C_n)^{-1}
       =\mt{1-X^{n+1}}{-X^n}{X^{n+2}}{X^{n+1}} H_f^{-1}.
\end{equation}
It has zero bottom row at zero and top row $(1,-b_f-\mathbf 1_{\{n=0\}})$. In particular even $E_0$ has its own valid first-row test. Since $f$ is the positive copy, applying this letter on a legal boundary column at $f$ gives the polynomial identity
\begin{equation}\label{test}
                E_n H_fY_j=\col{X^j-X^n}{X^{n+1}} .
\end{equation}
The difference in the top entry results from the two equal cross terms of degree $j+n+1$ cancelling.

\begin{prop}\label{returns}
Fix $n$ and specialize at $x$. A nonempty product over $\mathcal L(x)\cup\{E_n(x)\}$ takes $\Q S$ into itself if and only if its word, read in order of action, is a concatenation of one or more segments of the following form.
\begin{enumerate}
\item Initialize at a signed start copy.
\item Use any number of stationary letters there.
\item Follow a legal path to the positive final copy with local column $Y_n$.
\item Apply $E_n$.
\end{enumerate}
In particular such a word exists exactly when $Y_n$ is reachable at $f$ in the unsigned graph.
\end{prop}

\begin{proof}
The listed operations give a return by \eqref{test} with $j=n$. Conversely all letters satisfy Lemma~\ref{failure}, so no prefix of a returning word can reach a failed line. Before its first terminal letter a nonempty sequence must initialize, make only the permitted stationary moves and otherwise follow a legal path. Indeed the same tests as in Proposition~\ref{path} apply with \eqref{init} and \eqref{stationary}. Such a sequence alone ends with nonzero residue for the ratio, precluding return.

A terminal used directly on $\Q S$ fails, as does one used at the wrong signed vertex. At $f$ the local column must be $Y_j$ for some $j$, since $f$ is a program vertex. If $j\ne n$, then
\[
             v_p(x^j-x^n)=\min(j,n)<n+1 .
\]
The equality holds because $1-x^{|j-n|}$ is a unit. Divide \eqref{test} after evaluation by $x^{\min(j,n)}$. The top entry is a unit and the second entry is zero modulo $p$. This is again a failed line. Hence the first terminal must have $j=n$ and gives a genuine return. Any remaining suffix in order of action is a shorter returning word starting with the same line. Induction proves the decomposition. The choice of starting sign gives the converse from unsigned reachability.
\end{proof}

The valuation step in this proof is stronger than a check on the first digit of the period. When both $j$ and $n$ are positive, even very different values look identical modulo $p$ on the boundary line. Formula~\eqref{test} gives one more power of $x$ in the bottom coordinate than can occur in any nonzero difference in the top coordinate.

\section{Synchronization of ordinary lengths}\label{length}
\sectionmark{Word lengths}

Give the right alphabet
\[
          \mathcal R=\{K_i K_j: -M\le i,j\le M,\quad i,j\in\Z\}
\]
weight two on every letter. The use of consecutive pairs gives a prescribed relation between ordinary length and weight. We will realize that relation on a returning word on the left without any conditions on the running time.

\begin{lem}\label{segment}
Let $U$ be the polynomial matrix of one segment in Proposition~\ref{returns} up to and including its last arithmetic letter, with weight $m$. Then
\[
             E_n U= K_0^{n+1} K_{j_1}\cdots K_{j_m},
                         \qquad |j_i|\le M .
\]
In particular the right side has $n+1+m$ digits, equal to the total weight of the segment.
\end{lem}

\begin{proof}
The frame at the start is $L_y$ throughout the stationary moves. In these coordinates they supply zero blocks $B(0,w)$ next to $B(0,d+1)$ from initialization. Lemma~\ref{overlap} applies with at least $d$ positions available on the right. Thus \eqref{pathcorr} holds with the new weight $m$ in place of length. Multiplication by \eqref{terminaleq} removes the terminal frame and puts $K_0^{n+1}=B(0,n+1)$ on the left.
\end{proof}

\begin{prop}\label{sync}
For each $n$ for which the unsigned path exists, there are equally long nonempty words in $\mathcal L\cup\{E_n\}$ and $\mathcal R$ giving exactly the same polynomial matrix and having equal total weight.
\end{prop}

\begin{proof}
Take a segment with no stationary letters, and let $N$ be its ordinary length including initialization and the terminal. Its weight is
\[
                              W_0=N+d+n .
\]
Insert $a$ letters of weight 3 and $b$ letters of weight 1 at the start copy after initialization. This is allowed for arbitrary $a,b\ge0$. For the new word to have twice its length as weight we want
\[
                  W_0+3a+b=2(N+a+b),
            \qquad\text{or}\qquad a-b=N-d-n.
\]
Take $a=\max(0,N-d-n)$ and $b=\max(0,d+n-N)$. By Lemma~\ref{segment} the new segment has a digit expansion with exactly $2(N+a+b)$ digits. Group them in order into $N+a+b$ right letters. This proves both equalities.
\end{proof}

\begin{rem}\label{unconditional}
For each start copy the polynomial identity $J_{y,3}=J_{y,1}^{\,3}$ holds. It will persist under the rescaling by weight and the common change of basis below. Since the two determinants will differ, these are distinct letters. In particular the left alphabet and its union with the right alphabet fail to be codes on every input, independently of the halting condition.
\end{rem}

One can make a stronger assertion about a fixed returning word. If its weight is even, it already has a matching right word when lengths are unrestricted. Concatenate the digit expansions of its segments and group the digits in pairs. If its weight is odd its square has this property. The stationary moves in Proposition~\ref{sync} are needed to control both the parity and the resulting number of pairs.

\section{Strict positivity in common coordinates}\label{cone}
\sectionmark{Common coordinates}

The prime $p$ has so far controlled the exclusion of incorrect words. We choose $q$ once for each construction to obtain a second, real property. The same specialization will turn every generator, including any of the infinitely many possible terminal letters, into a strictly positive rational matrix after a fixed change of basis.

\subsection{Two estimates for a narrow cone}

For $r>0$ let
\[
             P_r=\mt{1}{1}{-r}{r},\qquad
      P_r^{-1}\col{u}{v}=\frac12\col{u-v/r}{u+v/r}.
\]
A column with $u>0$ has both new coordinates positive precisely when $|v/u|<r$. In the construction the two columns on which a matrix is tested approach the same line as $x$ tends to zero. The rate at which the second coordinates shrink is consequently important.

For the given $\eta>0$ fix a rational $0<\theta<1$ with
\begin{equation}\label{theta}
                         \frac{1+\theta}{1-\theta}<1+\eta.
\end{equation}
It will suffice to place all entries of each unscaled transformed matrix in the interval
\[
                      I_\theta=\left(\frac{1-\theta}{2},
                                             \frac{1+\theta}{2}\right).
\]
Any subsequent positive scaling preserves the relative bound. For fixed $R>0$ the input rays will be $(1,\pm Rx)^t$. If the corresponding images $(u,v)^t$ satisfy
\begin{equation}\label{criterion}
                         |u-1|+\frac{|v|}{Rx}<\theta ,
\end{equation}
then both transformed entries belong to $I_\theta$.

\begin{lem}\label{fixed}
Let $\mathcal A$ be a finite set of polynomial matrices $F$ with $F_{11}(0)=1$ and $F_{21}(0)=F_{22}(0)=0$. Choose an integer $R>0$ such that
\[
                        \frac{|[X]F_{21}|}{R}<\theta/3
                             \qquad(F\in\mathcal A).
\]
For all sufficiently small $x>0$ the matrices $P_{Rx}^{-1}F(x)P_{Rx}$ have entries in $I_\theta$.
\end{lem}

\begin{proof}
Apply $F(x)$ to the two columns of $P_{Rx}$. For the resulting $(u,v)^t$ we have
\[
 u=F_{11}(x)\pm RxF_{12}(x),\qquad
       \frac{v}{Rx}=\frac{F_{21}(x)}{Rx}\pm F_{22}(x).
\]
The first expression tends to 1 and the second to $[X]F_{21}/R$. The strict inequality \eqref{criterion} follows for the finite list simultaneously.
\end{proof}

\begin{lem}\label{uniformterminal}
For any fixed integer $R>0$, the matrices $P_{Rx}^{-1} E_n(x) P_{Rx}$ have entries in $I_\theta$ for all sufficiently small $x>0$, uniformly for $n\ge0$.
\end{lem}

\begin{proof}
On a column $(1,t)^t$, $|t|\le Rx$, the inverse state change first gives $(1-b_f t,t)^t$. By \eqref{terminaleq} the image under $E_n(x)$ has entries
\[
 u=(1-x^{n+1})(1-b_f t)-x^n t,\qquad
 v=x^{n+2}(1-b_f t)+x^{n+1}t .
\]
For $0<x<1$ we obtain
\[
 \begin{aligned}
 |u-1|&\le b_f R x+x(1+b_f R x)+R x,\\
 |v|/(Rx)&\le x(1+b_f R x)/R+x .
 \end{aligned}
\]
Both bounds tend to zero independently of $n$. This proves \eqref{criterion} even at $n=0$, when the coefficient of $t$ in the second term of $u$ has absolute value one.
\end{proof}

\subsection{Fixing the choices effectively}

Apply Lemma~\ref{fixed} to $\mathcal L\cup\mathcal R$. The required constant terms follow from \eqref{top}, \eqref{init}, \eqref{stationary} and the product formula for digits. Use the resulting $R$ also in Lemma~\ref{uniformterminal}. For this fixed $R$ choose a prime
\[
                               q>\max(p,2M)
\]
large enough for both lemmas at $x=p/q$. This choice is effective. Test the two bounds in the proof of Lemma~\ref{uniformterminal} by adding them and comparing with $\theta$, and test \eqref{criterion} for the finite fixed list. These are rational inequalities, and all sufficiently large primes work. No test involving an unknown period enters the choice.

We henceforth use $P=P_{Rx}$ for this construction. All transformed matrices are positive, and conjugation preserves their positive determinants. The common choice on the two sides ensures that a polynomial equality specializes to a rational equality in the same coordinates.

\section{Integer scaling and completeness}\label{integral}
\sectionmark{Integer scaling}

\subsection{A single scale per unit of weight}

For a letter $F$ with weight $w$ define
\[
                         [F]=c^w P^{-1}F(x)P ,
\]
where $c$ is a fixed positive integer chosen below. If $F_1\cdots F_k$ has total weight $w_*$, then
\begin{equation}\label{scaling}
           [F_1]\cdots[F_k]
                     =c^{w_*}P^{-1}(F_1\cdots F_k)(x)P .
\end{equation}
Thus comparisons up to proportionality are unchanged, and exact equality is preserved when weights match.

\begin{lem}\label{clear}
One can choose $c$ effectively so that all letters in $\mathcal L,\mathcal R$ and all $E_n$ yield matrices in $\TT$ with determinant $(c^2x)^w$, where $c^2x$ is an integer greater than one.
\end{lem}

\begin{proof}
Let $D_*$ clear the denominators of all products of one entry of $P^{-1}$ and one entry of $P$. Formula~\eqref{terminaleq} shows that the denominators in $E_n(x)$ divide $q^{n+2}$. Consequently $D_*q^{n+2}$ clears those in the conjugate. Since
\[
                              n+2\le 2(n+1),
\]
it suffices for $c$ to be a multiple of $D_*q^2$. Enlarge it by a common multiple of the denominators of the finitely many other conjugates. Every weight is at least one. Positivity follows from Section~\ref{cone}, and taking the determinant gives the asserted formula. In particular $c^2p/q$ is an integer greater than one.
\end{proof}

\subsection{The line in positive coordinates}

Let $e=(1,1)^t$. For the matrix $P=P_{Rx}$ we have $e^tP^{-1}=(1,0)$ and $P^{-1}S$ spans the line of $(-1,1)^t$. For a nonsingular matrix $A$ the following conditions are equivalent.
\begin{equation}\label{equalline}
 \begin{aligned}
    & A\text{ has equal column sums},\\
    & e^t A\text{ is a multiple of } e^t,\\
    & A\text{ preserves the line of }(-1,1)^t .
 \end{aligned}
\end{equation}
Indeed the difference of the column sums is the sum of the coordinates of the difference of the two columns. For $F\in\mathcal R$ the top row $(1,0)$ and weight 2 give $e^t[F]=c^2 e^t$. Hence every right letter has both column sums equal to $c^2$, and all right products preserve the required line.

\begin{proof}[Proof of Theorem~\ref{main} with the bounds of Theorem~\ref{uniform}]
Take the two fixed alphabets
\[
            G=\{[F]: F\in\mathcal L\},\qquad
            K=\{[F]: F\in\mathcal R\}.
\]
Given $\rho$, set $n=2^\rho-1$ and return the single matrix $E=[E_n]$. This is a total computable map of the input even though the number of digits in its entries need not be small. Lemma~\ref{clear} and \eqref{theta} give the required domain. The common determinant on the right follows from weight 2, and Lemma~\ref{free} gives projective freeness by \eqref{scaling}.

If $\rho\in\mathcal H$, Proposition~\ref{graph} gives the path and Proposition~\ref{sync} gives equally long words with an exact equality of equal weight. By \eqref{scaling} these yield an exact integral equality. This implies each of the four comparisons in the theorem. Conversely even the weakest comparison, proportionality of arbitrary products, implies equal column sums on the left by \eqref{equalline}. From a word with equal column sums undo the conjugation and the scalar in \eqref{scaling} to obtain a nonempty word preserving $\Q S$. Proposition~\ref{returns} and then Proposition~\ref{graph} imply $\rho\in\mathcal H$.

This proves many-one hardness of all five questions with their stated positive instances. The conditions are enumerable by listing finite nonempty words or pairs of words and checking the relevant equalities of integers. Proportionality can be tested by cross multiplication. Finally transposing each letter and reversing the word transposes the whole product and preserves the determinant and entry ratio. This gives the equal row sums assertion.
\end{proof}

\subsection{Rigidity on the reduction inputs}

\begin{cor}\label{exact}
On the inputs $[E_n]$ of this construction every proportional pair of nonempty products from the two sides is an equal pair. For any such pair, if the left weight is $w$ the right length is $w/2$.
\end{cor}

\begin{proof}
A proportional left product preserves the required line. By Proposition~\ref{returns} and Lemma~\ref{segment} its polynomial product in the original coordinates is a digit word of length $w$. If the right length is $k$, the right polynomial matrix is a digit word of length $2k$. Undo the scalars and basis change. Proportional digit products are equal with the same digit length by Lemma~\ref{free}. Thus $w=2k$, so the scalars in \eqref{scaling} agree as well.
\end{proof}

This conclusion is specific to the reduction inputs. Completeness does not require the problems to have identical yes instances for arbitrary matrices placed in the varying slot.

\section{Intersection of translated semigroups}\label{translation}
\sectionmark{Translations}

We turn to the version in which both generating sets are fixed. The initial padding is now available as an independent letter, and the unknown target is encoded in a translating matrix. We can choose exactly how many copies of the padding letter are needed to clear the denominators of the target.

\subsection{Nested cones}

Use $\FF$ on the left and $\mathcal D$ on the right, both with weight one. There is no input letter in either alphabet. The two bases need no longer agree. Fix $\theta$ as in \eqref{theta}. First choose $R_K$ as in Lemma~\ref{fixed} for $\mathcal D$. Then choose $R_F$ as in that lemma for $\FF$, additionally requiring
\begin{equation}\label{nested}
                        \frac{1+R_K}{R_F}<\theta/3 .
\end{equation}
We may take $R_F$ to be $R_K$ times the square of a positive integer. Put $P=P_{R_F x}$ and $Q=P_{R_K x}$, where we choose the prime $q$ anew. Define two unscaled translates
\[
                    A_0=P^{-1}Q,\qquad
                    B_{0,n}=P^{-1}H_f C_n(x)Q .
\]

\begin{lem}\label{translatecones}
For all sufficiently large primes $q$ the matrices
\[
       P^{-1}F(x)P,\quad Q^{-1}K_j(x)Q,\quad A_0,\quad B_{0,n}
\]
have entries in $I_\theta$ simultaneously for $F\in\FF$, $|j|\le M$ and $n\ge0$. All have positive determinant.
\end{lem}

\begin{proof}
The first two assertions follow from Lemma~\ref{fixed}. For $A_0$ the entries are $\tfrac12(1\pm R_K/R_F)$, each occurring twice, so \eqref{nested} suffices. For $B_{0,n}$ write $t=\pm R_K x$. The image of $(1,t)^t$ under $C_n(x)$ is
\[
              \col{1+x^n t}{-x+(1-x^{n+1})t}.
\]
After applying $H_f$ the resulting $(u,v)^t$ satisfies
\[
       |v|\le(1+R_K)x,\qquad
       |u-1|\le R_Kx+b_f(1+R_K)x .
\]
Consequently $|u-1|+|v|/(R_F x)<\theta$ for small $x$ uniformly in $n$. This proves the required bound and gives an effective criterion for choosing $q$. The determinants of the first two types equal $x$. The determinants of the translates both equal $R_K/R_F$ since $\det H_f=\det C_n=1$.
\end{proof}

The distinct cone widths are necessary for this particular translation. If the bases were identical the translating matrix $A_0$ would be the identity, with two zero entries. The narrower right cone ensures a strict interior inclusion even when the map between the original coordinates is the identity.

\subsection{Paying for the target denominator}

Require $q>\max(p,2M)$ as before. Choose a positive integer $c$ clearing the denominators of the first two finite families of Lemma~\ref{translatecones}. For the left alphabet take the matrices
\begin{equation}\label{gtrans}
              g_F=c\,q^{\mathbf 1_{\{F=D_0\}}}P^{-1}F(x)P
                       \qquad(F\in\FF),
\end{equation}
and for the right take $k_j=c Q^{-1}K_j(x)Q$. The distinguished factor $q$ multiplies only the separate padding letter. It is well defined since the other letters of $\FF$ have either a different first row at zero or, for initialization, a nonzero bottom left entry $-X\eps_y$ as a polynomial. For initialization the bottom left entry follows from $L_y=H_y C_0\diag(\eps_y,1)$.

Choose $c_0$ clearing all products of one entry of $P^{-1}$ and one entry of $Q$. Set
\begin{equation}\label{atrans}
                    A=c_0 A_0,\qquad
                    B_n=c_0 q^{n+1+d} B_{0,n}.
\end{equation}
These matrices are integral because $q^{n+1}C_n(x)$ is integral and $H_f$ has integer entries. The determinant and entry conditions follow from Lemma~\ref{translatecones}. Every $k_j$ has determinant $c^2x$ and both column sums $c$. Projective freeness follows from Lemma~\ref{free}.

\begin{proof}[Proof of Theorem~\ref{trans} and completion of Theorem~\ref{uniform}]
Let $G$ consist of the $g_F$ and $K$ of the $k_j$. For $\rho$ again put $n=2^\rho-1$, now returning $B=B_n$. Suppose first that $\rho\in\mathcal H$. Choose a successful signed path and take exactly $L=n+1+d$ padding letters before initialization. If the entire word has length $m$, Corollary~\ref{success} gives a polynomial equality
\[
                 F_1\cdots F_m=H_f C_n K_{j_1}\cdots K_{j_m}.
\]
After specialization, multiply on the left by $P^{-1}$ and on the right by $Q$. Inserting the scalar factors in \eqref{gtrans} and \eqref{atrans} gives
\[
                   g_{F_1}\cdots g_{F_m} A
                              = B_n k_{j_1}\cdots k_{j_m},
\]
since the scalar on either side is $c^m c_0 q^L$. This is the strongest of the four requested comparisons.

Conversely suppose arbitrary nonempty products give proportional translated matrices. Remove scalar factors, multiply on the left by $P$ and on the right by $Q^{-1}$. We obtain
\[
            F_1(x)\cdots F_m(x)\pr
                      H_f C_n(x)K_{i_1}(x)\cdots K_{i_k}(x)
\]
for some positive $m,k$. Applying these products to $S$ shows that the left product takes $\Q S$ to the line of $H_fY_n(x)$. Proposition~\ref{path} gives the path and Proposition~\ref{graph} yields $\rho\in\mathcal H$. Enumeration of finite words proves enumerability as before. All inequalities for the prescribed $\eta$ are preserved by the positive scalar factors. This proves the remaining claims.
\end{proof}

The proof does not require a restriction on where the padding letter occurs in a left word. Its position on every successful word is forced by the same residue argument as for the other letters. Equally, the converse places no restriction on the ratio of the two compared products in the proportional version.

\section{Further consequences and boundaries}\label{corollaries}
\sectionmark{Consequences}

\subsection{Determinant one over the rationals}

The integral proof uses positive powers of one integer as determinants. Over the rationals one can instead force a single determinant on both sides, including the varying input.

\begin{cor}\label{rational}
Replace $\TT$ in Theorems~\ref{main} and~\ref{trans} by the set of strictly positive rational matrices of determinant one. Both theorems remain true, including the bound on relative entry sizes of Theorem~\ref{uniform}.
\end{cor}

\begin{proof}
In the two constructions choose $x=(p/q)^2$ in place of $p/q$. Then $v_p(x)=2$, and every reduction modulo $p$ of an integer polynomial at $x$ is still its constant term. In \eqref{test} the valuation of the nonzero difference is $2\min(j,n)$ and the bottom entry has valuation $2(n+1)$. Division by $x^{\min(j,n)}$ works as before. The proof of Lemma~\ref{free} uses the leading coefficient bound with the denominator $q^2$ and numerator $p^2$, which are coprime. Equivalently, multiplying by $(q^2)^h$ for a polynomial of degree $h$ and reducing modulo $q$ still gives a contradiction. The real inequalities continue to hold for sufficiently large primes $q$.

For Theorem~\ref{main} take the scalar $x^{-w/2}=(q/p)^w$ on each letter of weight $w$. Each transformed determinant equals one. The equal-weight identity in Proposition~\ref{sync} still holds, and undoing the scalars preserves the line test. The two column sums of each right generator are $x^{-1}$.

For Theorem~\ref{trans} use the two bases of Lemma~\ref{translatecones} with $R_F/R_K$ a square. Scale each fixed letter on either side by $x^{-1/2}$ and both translates by $(R_F/R_K)^{1/2}$. No additional $q$ is needed on the padding letter. Take $d$ initial padding letters to obtain \eqref{pathcorr}. Equal length supplies identical scalars on the two sides. The converse again follows by passing to lines. The right column sums are now $x^{-1/2}$. All matrices are rational and strictly positive, and the finite witness tests remain effective.
\end{proof}

Among positive matrices of determinant one, proportionality already implies equality by taking determinants. The statement for that domain thus has only two distinct versions of intersection. Strict positivity rules out an identity product, so the conclusion gives a decision problem different from identity in the ambient rational group.

\subsection{Products with a common stochastic normalization}

A positive matrix with equal column sums has a unique positive scalar multiple whose column sums are 1. Transposing gives the corresponding row statement. By \eqref{equalline} the equal sums problem can therefore be read as existence of a product that becomes stochastic upon multiplication by a scalar. In the construction this scalar is known for every successful product once the word is given.

\begin{cor}\label{stoch}
There is a finite fixed set of strictly positive rational two-by-two matrices of positive determinant such that, on adjoining one strictly positive rational matrix of positive determinant, it is complete to decide whether some nonempty product is column stochastic. There is also such a set for row stochasticity. The relative entry bound can be imposed on the generators.
\end{cor}

\begin{proof}
Take the unscaled rational conjugates $P^{-1}F(x)P$ from Section~\ref{cone} on the left, with the single varying conjugate of $E_n(x)$. Any product with equal column sums is a return by Proposition~\ref{returns}. By Lemma~\ref{segment} and concatenation its product before conjugation has top row $(1,0)$. Since $e^t P^{-1}=(1,0)$, the column sums of the conjugate are exactly 1. The converse follows immediately by testing the sums of a stochastic product. Existence again encodes $\mathcal H$, and the check on any particular word is rational. Transpose to conclude.
\end{proof}

\subsection{A uniform bound for all products}

There is a simple geometric strengthening of the relative entry bound. If each member of an alphabet satisfies $\lambda<1+\eta$, every nonempty product satisfies $\lambda<(1+\eta)^2$. Indeed, at a fixed column the ratio between two rows of the product is bounded by the largest ratio between corresponding entries of the two rows of its leftmost factor. This follows by multiplying the two entrywise inequalities by the same positive vector. At a fixed row the analogous column bound comes from the rightmost factor. To compare entries at $(i,j)$ and $(k,l)$, use the intermediate entry at $(i,l)$. For a single factor the conclusion is immediate. This argument also applies to translated products including their end letters.

Thus for any specified rational $\delta>0$ the above completeness results hold with $\lambda<1+\delta$ throughout each generated semigroup, by choosing $(1+\eta)^2<1+\delta$. There is a related interpretation on the compact interval of probability columns. For $A=\left(\begin{smallmatrix}a&b\\ c&d\end{smallmatrix}\right)$ define the normalized action
\[
              \phi_A(t)=
            \frac{at+b(1-t)}{(a+c)t+(b+d)(1-t)},\qquad 0\le t\le1 .
\]
This is the first coordinate of $A(t,1-t)^t$ divided by the sum of both coordinates. Normalization commutes with successive applications in the sense that $\phi_{AB}=\phi_A\circ\phi_B$.

\begin{cor}\label{maps}
For any rational $0<\kappa<1$ there are two fixed finite lists of increasing rational fractional linear maps of $[0,1]$ into $(0,1)$ such that, on adjoining one such input map to the first list, existence of a common nonempty composition is complete. The result holds also with equal numbers of factors. All maps on the lists and the input can be required to have Lipschitz constant less than $\kappa$.
\end{cor}

\begin{proof}
Apply $\phi$ to the generators of Theorem~\ref{main}. If $u$ is the smallest entry of $A$ and $\lambda(A)<1+\eta$, then
\[
  0<\phi_A'(t)
     =\frac{\det A}{((a+c)t+(b+d)(1-t))^2}
     \le \frac{(1+\eta)^2-1}{4}.
\]
Choose $\eta$ small enough. The functions determine the matrices up to proportionality. Indeed if $\phi_A=\phi_B$, then $B^{-1}A$ fixes the two coordinate lines and the line of $(1,1)^t$, so it is scalar. Conversely proportional matrices give the same function. This proves hardness by the two proportional versions and enumerability by rational function identity. The conditions on a single input map can be checked directly, since the denominator is affine and the derivative is a constant divided by its square.
\end{proof}

Here equality means agreement on the entire interval. Two distinct maps may still have intersecting images. The line tested in \eqref{equalline} lies outside the interval of probability columns, so uniform contraction on that interval does not preclude the exact return test.

\subsection{Witness sizes and infinite intersections}

For any of the four intersection comparisons in Theorem~\ref{main}, the existence of one pair entails infinitely many distinct pairs of products. Raise both products to the same positive power. Equality, proportionality and an equality of lengths are preserved when applicable, and the sums of entries grow strictly. In particular emptiness and infinitude exhaust the possibilities for the ordinary intersection of the two semigroups.

There is no total computable bound in terms of the bit length of the input on the minimum possible maximum of the two witness lengths over yes instances. Such a bound would permit testing all word pairs up to the bound and deciding the corresponding complete set. The same reasoning applies to a single witness for equal column sums, and to the translated comparisons even though the powering argument need not respect translations. These consequences concern arbitrary word lengths. None gives a hardness estimate for a prescribed finite length.

\end{document}